\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{HTML}{184D63}
\definecolor{dualc}{HTML}{B4472E}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={The time constant of critical first-passage percolation on the square lattice},pdfauthor={Yan Ru Pei},pdfkeywords={first-passage percolation, critical percolation, time constant, square lattice, conformal loop ensemble, arm events}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Tr}{\mathbb T}
\newcommand{\1}{\mathbf 1}
\newcommand{\La}{\Lambda}
\newcommand{\cE}{\mathcal E}
\newcommand{\cK}{\mathcal K}
\newcommand{\B}{\mathrm B}
\newcommand{\rr}{\mathrm r}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Out}{Out}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries The time constant of critical first-passage percolation\\ on the square lattice}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 23, 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25577447}}
\begin{document}
\maketitle
\begin{abstract}
Give each edge of the square lattice an independent passage time that is \(0\) or \(1\) with probability \(1/2\) each. We show that the first-passage time from the origin to the boundary of the box \([-n,n]^2\), divided by \(\log n\), converges to \(1/(2\sqrt3\pi)\) almost surely and in mean, and that its variance divided by \(\log n\) converges to \(2/(3\sqrt3\pi)-1/(2\pi^2)\). For a general distribution function \(F\) with \(F(0)=1/2\) the two constants are multiplied by \(I\) and \(I^2\), where \(I\) is the infimum of the \(x>0\) with \(F(x)>1/2\). The almost sure limit needs no moment condition. These are the values that Yao found for sites of the triangular lattice, and we take them from his theorem. Damron, Hanson and Lam proved the extension to general laws on the triangular lattice. They also stated, without a written proof, that it holds on the square lattice, under suitable moment assumptions, once the limits are known there for one law. The new input is a recent preprint of OpenAI. It is not yet refereed, and a public audit disputes its proof. We take its result as given: the interface loops of critical bond percolation on the square lattice converge to the conformal loop ensemble CLE\(_6\). We use it only to compare the two lattices.
\end{abstract}

\section{Introduction}

\subsection{Results}

Let the edges \(e\) of the square lattice \(\Z^2\) carry independent nonnegative times \(t_e\) with a common distribution function \(F\). The time of a path is the sum of the times of its edges, and \(T(A,B)\) is the least time of a path from the set \(A\) to the set \(B\). We write \(\La_n=[-n,n]^2\cap\Z^2\) and \(\partial\La_n\) for the set of vertices with \(\|x\|_\infty=n\). First-passage percolation is called critical if \(F(0)=\frac12\), because \(\frac12\) is the critical probability of bond percolation on \(\Z^2\) \cite{Kesten80}. Then \(T(0,\partial\La_n)\) grows at most logarithmically under mild conditions, and one can ask for the constants. Put
\begin{equation}\label{eq:constants}
 \mu=\frac1{2\sqrt3\,\pi}\approx0.0919,\qquad \sigma^2=\frac2{3\sqrt3\,\pi}-\frac1{2\pi^2}\approx0.0719 .
\end{equation}

\begin{theorem}\label{th:bernoulli}
Let the edge times be \(0\) or \(1\) with probability \(\frac12\) each. As \(n\to\infty\),
\[
 \frac{T(0,\partial\La_n)}{\log n}\to\mu\quad\text{almost surely and in }L^1,\qquad \frac{\Var T(0,\partial\La_n)}{\log n}\to\sigma^2 .
\]
\end{theorem}

\begin{theorem}\label{th:general}
Let \(F(0-)=0\) and \(F(0)=\frac12\), and let \(I=\inf\{x>0:F(x)>\frac12\}\in[0,\infty)\). Let \(t_1,\dots,t_4\) be independent with distribution function \(F\). As \(n\to\infty\):
\begin{enumerate}
\item[(a)] \(T(0,\partial\La_n)/\log n\to I\mu\) almost surely, without any moment condition.
\item[(b)] If \(\E\min(t_1,\dots,t_4)<\infty\), then \(\E T(0,\partial\La_n)/\log n\to I\mu\).
\item[(c)] If \(\E\min(t_1,\dots,t_4)^2<\infty\), then \(\Var T(0,\partial\La_n)/\log n\to I^2\sigma^2\).
\end{enumerate}
\end{theorem}

If \(I=0\), the theorem says that the time, its mean and its variance are \(o(\log n)\). A path from \(0\) uses one of the four edges at \(0\), so \(T(0,\partial\La_n)\) is at least the minimum of their times. Hence the conditions in (b) and (c) are necessary for the mean and the variance to be finite.

\subsection{What the proof rests on}\label{sec:status}

The proof of Theorem~\ref{th:bernoulli} uses one result of the preprint \cite{OAI}, which has not been refereed. It is the case \(q=1\) of part (ii) of its Theorem~1.1: the collection of all interface loops of critical bond percolation in the plane converges in law, as the mesh of the lattice tends to \(0\), to the nested whole-plane CLE\(_6\). The convergence is in a topology in which all loops above any given size are matched one to one. We take this statement as given. An AI-assisted check of the parts of \cite{OAI} on which it rests, which took the published results used there for granted, found several points that need repairs, none of which in our view affects the statement. The main ones are the proof of Lemma~14.1 there, where the printed references form a circle which an estimate in the same proof removes, and some steps in Section~9 which are not written out.

A public audit \cite{Jardine}, carried out with AI agents, concludes that the main theorem of \cite{OAI} is not established by the proof as written. It rates this finding critical, and reports that three further AI checks tried to refute it and did not. The objection concerns the power saving in (9.7) of \cite{OAI} (Section~9.3 there, Section~7.3 in the numbering of the audit), which is used to estimate mixed second differences of a certain function. According to the audit, its derivation never uses the differences. The same argument would then also bound the function itself, which contradicts other statements of \cite{OAI}, so that some step would have to be false. We considered this objection, again with AI assistance, and do not agree with it. The function contains two insertions. Each of them is a sum over the position of a marked step on a lattice path which starts at a boundary point \(p\). After taking differences only finitely many positions remain, all far from \(p\), and the path from \(p\) to them carries a plain string. So an insertion then costs only a constant. For the function itself the number of positions is of the order of the inverse mesh size. In the copies which are reflected an odd number of times the text gives no bound for this sum, because there the rule for deforming the path holds only in the other winding expansion. So the argument, as written, does not give a power saving for the function itself. The point is disputed, and all results of the present paper depend on it. Our check does not replace peer review.

Theorem~\ref{th:general} uses \cite{OAI} only through the proof of Theorem~\ref{th:bernoulli}. Everything else that we use from the literature is published.

\paragraph{Change since version 2.} Only the account of the status of \cite{OAI} has changed. In the reply to the audit, a remark on the cost at the boundary point in (9.7) is removed, because it is not a separate reason, and a sentence on the further checks of the audit is added. The remark on Lemma~14.1 now says that its proof contains the estimate which removes the circle. Version 2 differed from version 1 only in the same account and in the abstract. The theorems and proofs are the same in all versions.

\subsection{Previous work}

Chayes, Chayes and Durrett \cite{CCD} proved that for times \(0\) and \(1\) on \(\Z^2\) the mean of \(T(0,\partial\La_n)\) is of order \(\log n\). Kesten and Zhang \cite{KZ} proved a central limit theorem on \(\Z^2\), with a normalization of order \((\log n)^{1/2}\), for laws with enough moments and no mass in an interval \((0,C_0]\). Zhang \cite{Zhang} showed that the time may stay bounded for other critical laws. Damron, Lam and Wang \cite{DLW} found the order of the mean and of the variance on \(\Z^2\) for general critical laws, up to constants, and, under moment conditions, a central limit theorem whenever the variance diverges.

The constants were known on the triangular lattice, where the times are given to the sites. For times \(0\) and \(1\) Yao proved a law of large numbers \cite{Yao14} and then found the values \eqref{eq:constants} \cite{Yao}. This answered a question of Kesten and Zhang for that lattice. His proof uses the scaling limit of Camia and Newman \cite{CN} and the conformal radii of CLE\(_6\) computed by Schramm, Sheffield and Wilson \cite{SSW}, and he restricts it to the triangular lattice because the scaling limit was not known elsewhere. For times from a boundary point in a half-plane, Jiang and Yao \cite[Remark~1]{JY} expect their constants also for bond percolation on \(\Z^2\), once the exploration path there is known to converge to SLE\(_6\). Our values are Yao's; we do not compute them again.

Damron, Hanson and Lam \cite{DHL} extended Yao's limits on the triangular lattice to all laws with \(F(0)=\frac12\). There the constants are \(I\mu\) and \(I^2\sigma^2\) too, with six weights in place of four in the moment conditions. They also state \cite[Remark~1(2)]{DHL} that their method covers a large class of planar lattices, including the square lattice: if the limits are known there for one law, they hold for general laws, under suitable moment assumptions. So Theorem~\ref{th:general} is their announced extension, once Theorem~\ref{th:bernoulli} is known. They indicate which arm estimates have to replace the exact exponents, but do not write out the proof for \(\Z^2\), so we give a proof here, with exact moment conditions.

Two other preprints, by Tsai, Yam and Zhou \cite{TYZ} and by Zhou \cite{ZhouSLE}, claim that the exploration path of critical bond percolation on \(\Z^2\) converges to SLE\(_6\). We have not checked them and use neither.

\subsection{Idea of the proof}

For times \(0\) and \(1\), the time to cross an annulus is the largest number of disjoint closed circuits in it. Explore these circuits from the inside. Outside the innermost one the configuration is fresh, so one may exchange the two colours there. Repeating this turns closed circuits into circuits of alternating colours, and between two successive ones there is exactly one interface loop. On the triangular lattice this is exact, and it is how Yao passes from times to loops. On \(\Z^2\) the exchange of colours also exchanges the lattice with its dual, and this moves everything by one lattice step. We show that the step matters only if two circuits come close to each other at a point with six disjoint arms, or in a similar situation at the boundary, and that this has probability tending to \(0\). So on both lattices the time across \(\La_{Mn}\setminus\La_n\) has, up to an error of at most \(1\) and in the limit \(n\to\infty\), the law of the same functional of CLE\(_6\). Adding up scales costs a bounded error per factor \(M\). With \(M\to\infty\) the constants on the two lattices agree.

For general laws the lower bound is clear, since a nonzero time is at least \(I\). For the upper bound we show that two large open clusters which are one closed edge apart are, with high probability, one closed edge apart at many places. So one of these edges has a time close to \(I\).

On \(\Z^2\) two disjoint closed circuits may touch at a vertex. Therefore we need a bound for five arms that are only edge-disjoint. This is Lemma~\ref{le:arms}, which we derive from the known bound for vertex-disjoint arms.

\section{Arm estimates}\label{sec:arms}

\paragraph{Conventions.} An edge is \emph{open} if its time is \(0\) and \emph{closed} otherwise. Open edges have probability \(\frac12\). The dual lattice is \(\Z^2+s\) with \(s=(\frac12,\frac12)\), and \(e^*\) is the dual edge that crosses \(e\). A \emph{closed path} or \emph{closed circuit} is a self-avoiding path or circuit in the dual lattice all of whose edges cross closed edges. An \emph{open path} or \emph{circuit} is one in \(\Z^2\) made of open edges. We call open and closed the two colours. Under duality the closed edges form a configuration of critical percolation on the dual lattice, so each statement below also holds with the colours exchanged. \emph{Disjoint} means without a common edge, unless we say \emph{vertex-disjoint}. So disjoint paths of one colour may share vertices. Paths of different colours never share a vertex or an edge. Distances are sup-distances, \(\La_r(x)=x+\La_r\), and \(C,c>0\) are constants that may change from line to line. An index, as in \(C_M\), names parameters on which a constant depends. \emph{Dyadic} numbers are powers of \(2\).

An \emph{arm} between distances \(r\) and \(R\) of \(x\) is an open or closed path in the annulus \(\La_R(x)\setminus\La_{r}(x)\) from its inner to its outer boundary. Replacing \(x\) by a dual vertex or shifting it by a bounded distance changes the bounds below only by constants. We write \(1\) for an open and \(0\) for a closed arm and list arms in cyclic order.

\paragraph{Known estimates.} We use the bounds of Russo, Seymour and Welsh \cite{Russo,SW78} (RSW), the inequality of van den Berg and Kesten \cite{BK} (BK) and its extension by Reimer \cite{Reimer} to events that are not monotone. RSW gives \(c>0\) such that
\begin{equation}\label{eq:one}
 \Prob(\text{there is an arm of a given colour between distances \(r\) and \(R\)})\le C(r/R)^{c}\qquad(1\le r\le R).
\end{equation}
By \cite[Proposition~6.6]{DMT} with cluster weight \(1\), for \(1\le r\le R\),
\begin{equation}\label{eq:five}
 \Prob(\text{five vertex-disjoint arms with cyclic pattern }1\,0\,1\,0\,1)\le C(r/R)^2 ,
\end{equation}
\begin{equation}\label{eq:three}
 \Prob(\text{three vertex-disjoint arms in a half-plane, in the order }1\,0\,1)\le C(r/R)^2 .
\end{equation}
In \eqref{eq:three} the arms are around a point of the boundary line. In \eqref{eq:five} the first and the last arm are neighbours of the same colour.

We fix \(c\) as in \eqref{eq:one} and a number \(a\) with \(0<a<\min(c,1)\). Then for \(N\ge1\), with sums over dyadic \(\rho\) and \(\tau\),
\begin{equation}\label{eq:sum}
 \sum_{1\le\rho\le\tau\le N}\rho\tau\cdot\rho^{-2-c}\Bigl(\frac\rho\tau\Bigr)^2\Bigl(\frac\tau N\Bigr)^a
 =N^{-a}\sum_{\rho}\rho^{1-c}\sum_{\tau\ge\rho}\tau^{a-1}\le CN^{-a}\sum_\rho\rho^{a-c}\le CN^{-a},
\end{equation}
\begin{equation}\label{eq:sumb}
 \sum_{1\le\tau\le N}\tau\cdot\tau^{-2}\Bigl(\frac\tau N\Bigr)^a\le CN^{-a} .
\end{equation}
These sums appear whenever we count points near the boundary of a box of size \(N\). There are at most \(C\rho\tau\) points at distance about \(\rho\) from the boundary and about \(\tau\) from the nearest corner. The three factors are for six arms up to distance \(\rho\), three arms in a half-plane between \(\rho\) and \(\tau\), and one arm between \(\tau\) and \(N\).

\paragraph{Arms that share vertices.} Two closed circuits around the same box can be disjoint and still touch. So we need the following version of \eqref{eq:five}.

\begin{lemma}\label{le:arms}
For \(1\le r\le R\) let \(\cE(r,R)\) be the event that there are two closed arms \(C_1,C_2\), an open arm in one of the two sectors into which \(C_1\) and \(C_2\) divide the annulus, and two disjoint open arms in the other sector. Then
\[
 \Prob(\cE(r,R))\le C(r/R)^2 .
\]
The same holds with the colours exchanged. Consequently the probability of six disjoint arms with cyclic pattern \(0\,1\,1\,0\,1\,1\), \(1\,0\,0\,1\,0\,0\) or \(1\,0\,1\,0\,1\,0\) is at most \(C(r/R)^{2+c}\).
\end{lemma}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\begin{scope}
\draw[black!55] (0,0) circle (0.55);
\draw[black!55] (0,0) circle (2.75);
\draw[dualc,thick,densely dashed] (100:0.55) .. controls (110:1.3) and (95:2) .. (105:2.75);
\draw[dualc,thick,densely dashed] (-95:0.55) .. controls (-105:1.3) and (-90:2) .. (-100:2.75);
\draw[ink,thick] (180:0.55) .. controls (170:1.3) and (190:2) .. (180:2.75);
\draw[ink,thick] (25:0.55) .. controls (28:1.0) and (20:1.3) .. (0:1.6);
\draw[ink,thick] (-25:0.55) .. controls (-28:1.0) and (-20:1.3) .. (0:1.6);
\draw[ink,thick] (0:1.6) .. controls (10:1.9) and (22:2.2) .. (24:2.75);
\draw[ink,thick] (0:1.6) .. controls (-10:1.9) and (-22:2.2) .. (-24:2.75);
\draw[dualc,thick,densely dashed] (0:1.6) .. controls (28:1.75) and (55:1.6) .. (101:1.45);
\draw[dualc,thick,densely dashed] (0:1.6) .. controls (-28:1.75) and (-55:1.6) .. (-99:1.45);
\fill (0:1.6) circle (1.7pt);
\node at (0:2.02) {\small\(w\)};
\node[dualc] at (116:2.1) {\small\(C_1\)};
\node[dualc] at (-112:2.1) {\small\(C_2\)};
\node[dualc] at (50:1.98) {\small\(L_1\)};
\node[dualc] at (-50:1.98) {\small\(L_2\)};
\node[ink] at (31:2.42) {\small\(A\)};
\node[ink] at (-32:2.42) {\small\(A'\)};
\node[ink] at (0:0.95) {\small\(J,J'\)};
\node at (0,-3.2) {\small (a)};
\end{scope}
\begin{scope}[shift={(7.6,0)}]
\draw[black!55] (0,0) circle (0.42);
\draw[black!55] (0,0) circle (2.75);
\fill (0,0) circle (1.7pt);
\node at (0.2,0.14) {\footnotesize\(x\)};
\draw[dualc,thick,densely dashed] (-2.63,-0.8) .. controls (-1.2,-0.62) and (-0.6,-0.3) .. (0,-0.3) .. controls (0.6,-0.3) and (1.2,-0.62) .. (2.63,-0.8);
\draw[dualc,thick,densely dashed] (-2.58,0.95) .. controls (-1.2,0.35) and (-0.5,-0.16) .. (0,-0.16) .. controls (0.5,-0.16) and (1.2,0.35) .. (2.58,0.95);
\draw[ink,thick] (0,-0.36) .. controls (0.25,-1.2) and (-0.3,-1.9) .. (0.1,-2.75);
\draw[ink,thick] (0,0) .. controls (-0.25,1.0) and (0.3,1.8) .. (-0.1,2.75);
\node[dualc] at (2.05,-1.05) {\small\(\gamma_1\)};
\node[dualc] at (2.0,1.05) {\small\(\zeta\)};
\node[ink] at (0.42,1.9) {\small\(\pi\)};
\node[ink] at (0.98,-1.75) {\small inner arm};
\node at (0,-3.2) {\small (b)};
\end{scope}
\end{tikzpicture}
\caption{Solid: open paths. Dashed: closed paths. (a) Proof of Lemma~\ref{le:arms}. If two disjoint open arms cannot be made vertex-disjoint, every open crossing of the sector passes through some vertex \(w\). There are six arms at \(w\), and those called \(A,A',L_1,J,L_2\) are vertex-disjoint. (b) Case (1a) in the proof of Lemma~\ref{le:switch}. The circuits \(\gamma_1\) and \(\zeta\) come close to each other at \(x\) and give six arms.}\label{fig:arms}
\end{figure}

\begin{proof}
The last statement follows from the first. Each of the three patterns contains the arms of \(\cE(r,R)\) or of the event with exchanged colours, together with a sixth arm disjoint from them. By Reimer's inequality and \eqref{eq:one} this arm gives a factor \(C(r/R)^c\).

Fix \(r\ge1\), and let \(q(R)=\Prob(\cE(r,R))\). We may assume \(R\ge2^{10}r\). Suppose that \(\cE(r,R)\) occurs, and let \(S\) be the sector with two disjoint open arms. The arms \(C_1\) and \(C_2\) are vertex-disjoint. Indeed, if they met, one of the two sectors would be pinched there, and no open arm could cross it. Two of the open arms in different sectors are vertex-disjoint too, since \(C_1\) and \(C_2\) separate them.

\emph{Vertex-disjoint arms or a cut vertex.} Consider the graph of open edges in \(S\), and call its paths from \(\partial\La_r\) to \(\partial\La_R\) crossings. If there are two vertex-disjoint crossings, there are five vertex-disjoint arms with the pattern of \eqref{eq:five}, and this has probability at most \(C(r/R)^2\). Otherwise, by Menger's theorem, some vertex lies on all crossings. All crossings visit the vertices with this property in the same order. Let \(w\) be the last of them. See Figure~\ref{fig:arms}(a).

\emph{Arms at \(w\).} Two disjoint crossings pass through \(w\). Their parts before \(w\) are disjoint open paths \(J,J'\) from \(w\) to \(\partial\La_r\).
If \(w\notin\partial\La_R\), there are two open paths \(A,A'\) in \(S\) from \(w\) to \(\partial\La_R\) that have only \(w\) in common. Otherwise, by Menger's theorem, a vertex \(w'\ne w\) would lie on all open paths in \(S\) from \(w\) to \(\partial\La_R\). Then \(w'\) would lie on all crossings and come after \(w\), against the choice of \(w\).

If we declare the edges at \(w\) closed, there is no crossing. So there is a closed path \(\kappa\) in \(S\) from \(C_2\) to \(C_1\) for the changed configuration. We choose it such that only its ends are on \(C_1\) and \(C_2\). It must cross an edge at \(w\) which is open in the true configuration, since otherwise there would be no crossing. Let \(L_2\) be the part of \(\kappa\) from \(C_2\) to the first face at \(w\), and \(L_1\) the part from the last face at \(w\) to \(C_1\). Both are closed in the true configuration. The first and the last face are different, since otherwise \(L_2\cup L_1\) would block all crossings. The curve formed by \(L_2\), \(w\) and \(L_1\) separates the inner from the outer side of \(S\), and an open path can cross it only at \(w\). So \(J\) and \(J'\) are on its inner side and \(A\) and \(A'\) on its outer side. We extend \(L_1\) along \(C_1\) and \(L_2\) along \(C_2\) to \(\partial\La_r\) and keep the names. Then \(A,A',L_1,J,L_2\) are vertex-disjoint apart from \(w\), in this cyclic order, with colours \(1\,1\,0\,1\,0\). This is the pattern of \eqref{eq:five}. The path \(J'\) is disjoint from all of them. By \eqref{eq:five}, Reimer's inequality and \eqref{eq:one},
\begin{equation}\label{eq:sixw}
 \Prob(\text{six such arms from \(w\) to distance }d)\le Cd^{-2-c}.
\end{equation}

\emph{Vertices \(w\) in the bulk.} Let \(\|w\|_\infty\in[u,2u)\) with \(u\) dyadic.

If \(u\le16r\), the arms \(C_1\), \(C_2\), the open arm in the other sector and \(A,A'\) give five vertex-disjoint arms between distances \(64r\) and \(R\). So the probability that such a \(w\) exists is at most \(C(r/R)^2\).

If \(16r<u\le R/16\), three events occur in disjoint regions: \(\cE(r,u/4)\), by restriction of the original arms; the event in \eqref{eq:sixw} with \(d=u/4\), because all six arms at \(w\) reach this distance; and five vertex-disjoint arms between distances \(4u\) and \(R\), as before. There are at most \(Cu^2\) vertices \(w\). So these \(w\) contribute at most
\[
 Cu^2\,q(u/4)\,u^{-2-c}(u/R)^2=C\,u^{-c}\,q(u/4)\,(u/R)^2 .
\]

\emph{Vertices \(w\) near \(\partial\La_R\).} Let \(u>R/16\). We keep the event \(\cE(r,R/64)\) and use arms at \(w\) only up to distance \(R/32\). Let \(\rho\) be the distance of \(w\) from \(\partial\La_R\) plus \(1\), and \(\tau\ge\rho\) the distance from the nearest corner plus \(1\). Up to distance \(\rho\) there are six arms, unless \(\rho=1\). Between distances \(2\rho\) and \(\tau/2\) of a closest point on \(\partial\La_R\) the arms \(L_2,J,L_1\) are vertex-disjoint and lie in a half-plane. Beyond distance \(2\tau\) from the corner there is still the arm \(J\). By \eqref{eq:sixw}, \eqref{eq:three}, \eqref{eq:one} and \eqref{eq:sum} the expected number of such \(w\) is at most \(CR^{-a}\), and these \(w\) contribute at most \(C\,q(R/64)\,R^{-a}\).

\emph{Conclusion.} Let \(h(R)=\sup_{r\le R'\le R}q(R')(R'/r)^2\). We multiply the bounds by \((R/r)^2\) and use \(c>a\). Since \(q\) is decreasing we may replace \(R/64\) by a comparable dyadic number. So
\[
 h(R)\le C+C\sum_{\substack{v\text{ dyadic}\\ r\le v\le R/32}}v^{-a}\,h(v) .
\]
By induction over the dyadic scales, \(h(R)\le C\prod_{i\ge0}(1+C2^{-ai})\). This is a finite constant, which does not depend on \(r\) or \(R\).
\end{proof}

\paragraph{Arms with defects.} Let \(\theta\) be the exponent of one of the patterns above: \(\theta=2+c\) for the six arms of Lemma~\ref{le:arms}, \(\theta=2\) for three arms in a half-plane. Suppose that among the dyadic annuli between distances \(r\) and \(R\) there are at most \(k\) such that each run of consecutive other annuli is crossed by arms of this pattern. This event has probability at most
\begin{equation}\label{eq:defects}
 C_k\,\bigl(1+\log(R/r)\bigr)^k\,(r/R)^\theta .
\end{equation}
Indeed there are at most \(C_k(1+\log(R/r))^k\) choices of the exceptional annuli. The runs are at most \(k+1\) in number and depend on different edges, and the product of their bounds is at most \(C_k(r/R)^\theta\). This covers arms that contain at most \(k\) edges of the wrong colour, with \(2k\) in place of \(k\), because an edge has its ends in at most two annuli. It also covers arms that fail to be disjoint in a bounded number of annuli.

\section{One annulus}\label{sec:annulus}

In this section and the next the times are \(0\) and \(1\). We compare \(\Z^2\) with the triangular lattice \(\Tr\), in its regular embedding with mesh one, whose sites are open or closed with probability \(\frac12\) each.

\paragraph{Conventions on \(\Tr\).} On \(\Tr\) the time \(T(A,B)\) is the least number of closed sites on a path from \(A\) to \(B\), where sites of \(A\) are not counted. \(\La_n\) is the set of sites in \([-n,n]^2\), and \(\partial\La_n\) is the set of sites of \(\La_n\) with a neighbour outside \(\La_n\). Circuits are circuits of sites, and disjoint means without a common site.

For integers \(M\ge2\) and \(n\ge1\) let
\[
 T_n^M=T(\La_n,\Z^2\setminus\La_{Mn})\ \text{ on }\Z^2,\qquad T_n^M=T(\La_n,\partial\La_{Mn})\ \text{ on }\Tr .
\]
On \(\Z^2\) a closed circuit is \emph{inside} \(\La_N\) if each edge that it crosses has an end in \(\La_N\), and an open circuit is inside \(\La_N\) if its vertices are in \(\La_N\). On \(\Tr\) we consider circuits in \(\La_{Mn}\setminus\La_n\).

\begin{proposition}\label{pr:annulus}
For every \(M\) there are numbers \(a(M)\) and \(w(M)\), the same for both lattices, such that on each of the two lattices
\begin{equation}\label{eq:annulus}
 \limsup_{n\to\infty}\bigl|\E T_n^M-a(M)\bigr|\le1,\qquad \limsup_{n\to\infty}\bigl|(\Var T_n^M)^{1/2}-w(M)\bigr|\le1 .
\end{equation}
Moreover \(\Prob(T_n^M\ge x)\le C_Me^{-c_Mx}\) for all \(n\ge1\) and \(x\ge0\).
\end{proposition}

The rest of this section proves the proposition. \(M\) is fixed, and constants may depend on it.

\subsection{Times and circuits}

For a closed circuit \(\gamma\) on \(\Z^2\) let \(\Out(\gamma)\) be the set of edges of \(\Z^2\) whose dual edge lies in the closed exterior of \(\gamma\) and is not an edge of \(\gamma\). Let \(t_{\mathrm c}(\gamma)\) be the largest number of disjoint closed circuits around \(\gamma\) inside \(\La_{Mn}\) that cross only edges of \(\Out(\gamma)\). They may share vertices with \(\gamma\) and with each other. Then
\begin{equation}\label{eq:circuits}
 T_n^M=\text{largest number of disjoint closed circuits around }\La_n\text{ inside }\La_{Mn}.
\end{equation}
Indeed a path from \(\La_n\) to the outside crosses each circuit at a closed edge. Conversely, let \(D_i\) be the set of vertices at time at most \(i\) from \(\La_n\). For \(i<T_n^M\) the edges between \(D_i\) and the unbounded component of its complement are crossed by a closed circuit. They lead from time \(i\) to time \(i+1\), so these circuits are disjoint for different \(i\).

If \(T_n^M\ge1\), let \(\gamma_1\) be the circuit that belongs to \(D_0\). It is the innermost closed circuit around \(\La_n\). All vertices just outside \(\gamma_1\) have time \(1\). So \(T_n^M=1+t_{\mathrm c}(\gamma_1)\), and by the same argument
\begin{equation}\label{eq:cut}
\begin{minipage}{0.84\textwidth}
\(t_{\mathrm c}(\gamma_1)\) is the least number of closed edges on a path in \(\Out(\gamma_1)\) from the vertices just outside \(\gamma_1\) to the outside of \(\La_{Mn}\).
\end{minipage}
\end{equation}
Given \(\gamma_1\) and the configuration on and inside it, the edges of \(\Out(\gamma_1)\) are independent and open with probability \(\frac12\).

\subsection{Exchanging the colours}

Given \(\gamma_1\), we define a new configuration \(\hat\omega\) on \(\Out(\gamma_1)\). For \(e\in\Out(\gamma_1)\) let \(f=e^*-s\), which is an edge of \(\Z^2\). If \(f\in\Out(\gamma_1)\), then \(e\) is open in \(\hat\omega\) if and only if \(f\) is closed in \(\omega\). Otherwise the state of \(e\) in \(\hat\omega\) is decided by an independent fair coin. Let \(\omega_1\) be \(\omega\) on and inside \(\gamma_1\) and \(\hat\omega\) on \(\Out(\gamma_1)\). The map \(e\mapsto f\) is injective, so \(\omega_1\) is again a configuration of critical percolation, and \(\gamma_1\) is its innermost closed circuit around \(\La_n\). Let \(t_{\mathrm o}(\gamma_1)\) be the largest number of disjoint \(\omega_1\)-open circuits around \(\gamma_1\) inside \(\La_{Mn}\) with edges in \(\Out(\gamma_1)\). As in \eqref{eq:cut}, it is the least number of \(\hat\omega\)-open edges crossed by a dual path from \(\gamma_1\) to the outside of \(\La_{Mn}\) that crosses only edges of \(\Out(\gamma_1)\).

\begin{lemma}\label{le:switch}
For every \(k\), the probability that \(t_{\mathrm c}(\gamma_1)\ne t_{\mathrm o}(\gamma_1)\) and that one of the two numbers is at most \(k\) tends to \(0\) as \(n\to\infty\).
\end{lemma}

\begin{proof}
Let \(B\) be the set of vertices inside \(\gamma_1\) or within distance \(4\) of \(\gamma_1\). For a path from \(B\) to the outside of \(\La_{Mn-4}\) count the \(\omega\)-closed edges after its last visit to \(B\), and let \(m\) be the least such number. A path as in \eqref{eq:cut} contains a path of this kind, so \(t_{\mathrm c}(\gamma_1)\ge m\). Take a dual path as in the description of \(t_{\mathrm o}(\gamma_1)\) and translate it by \(-s\). After its last visit to \(B\) the translated path uses only edges of \(\Out(\gamma_1)\), so the number of \(\hat\omega\)-open edges crossed by the dual path is at least the number of \(\omega\)-closed edges on this part of the translated path. So \(t_{\mathrm o}(\gamma_1)\ge m\) as well.

Suppose that the two numbers differ and that one of them is at most \(k\). Then \(m\le k\) and one of them is larger than \(m\). Let \(\pi\) be an optimal path for \(m\), from its last vertex \(x\) in \(B\) to its first vertex \(y\) outside \(\La_{Mn-4}\). It has at most \(k\) closed edges, which we call defects. If \(B\) is not contained in \(\La_{Mn-4}\), then \(m=0\) and we take for \(x=y\) a vertex of \(B\) outside \(\La_{Mn-4}\).

\emph{Case 1: \(t_{\mathrm c}(\gamma_1)>m\).} There are \(m+1\) disjoint closed circuits around \(\gamma_1\) as in the definition of \(t_{\mathrm c}\), and \(\pi\) can cross at most \(m\) of them. So it does not cross one of them, which we call \(\zeta\).

(1a) Let \(x\) be outside \(\zeta\). Then \(\zeta\) separates \(\gamma_1\) from \(x\) and passes within distance \(5\) of \(x\). From distance \(10\) of \(x\) there are six disjoint arms in this cyclic order (Figure~\ref{fig:arms}(b)): an open arm inside \(\gamma_1\), which exists since every vertex just inside \(\gamma_1\) is joined to \(\La_n\) by an open path; \(\gamma_1\); \(\zeta\); the path \(\pi\), open with at most \(k\) defects; \(\zeta\); \(\gamma_1\). The pattern is \(1\,0\,0\,1\,0\,0\). The circuits \(\gamma_1\) and \(\zeta\) are disjoint but may share vertices, so this is a place where we need Lemma~\ref{le:arms}.

(1b) Let \(x\) be inside \(\zeta\). Then \(y\) is inside \(\zeta\) too. Since \(\zeta\) is inside \(\La_{Mn}\), it passes within distance \(5\) of \(y\), between \(y\) and the outside. So from \(y\) there are three arms in a half-plane that contains \(\La_{Mn}\): \(\zeta\); the path \(\pi\) backwards to \(x\), then a link of at most \(20\) steps to \(\gamma_1\), then the inner open arm to \(\La_n\); and \(\zeta\). The middle arm is open with at most \(k+20\) defects. The link may cross \(\zeta\), but it stays within distance \(30\) of \(x\) and so meets a bounded number of dyadic annuli around \(y\). We give these up as in \eqref{eq:defects}.

\emph{Case 2: \(t_{\mathrm o}(\gamma_1)>m\).} The dual path \(\pi+s\) crosses at most \(m\) edges that are open in \(\omega_1\). So some \(\omega_1\)-open circuit \(\hat\zeta\) around \(\gamma_1\), as in the definition of \(t_{\mathrm o}\), is not crossed by \(\pi+s\). In the configuration \(\omega_1\) we find:

(2a) If \(x\) is outside \(\hat\zeta\), there are six arms at \(x\): the inner open arm; \(\gamma_1\); \(\hat\zeta\); the path \(\pi+s\), closed with at most \(k\) defects; \(\hat\zeta\); \(\gamma_1\). The pattern is \(1\,0\,1\,0\,1\,0\).

(2b) If \(x\) is inside \(\hat\zeta\), there are three arms at \(y\) in a half-plane: \(\hat\zeta\); the path \(\pi+s\) backwards, then a link of at most \(20\) steps to \(\gamma_1\), then \(\gamma_1\), closed with at most \(k+20\) defects; \(\hat\zeta\). The link is treated as in (1b).

\emph{Lengths of the arms.} A circuit around \(\La_n\) contains points at distance at least \(n\) from each of its points. So the arms along \(\gamma_1\), \(\zeta\) and \(\hat\zeta\) reach distance \(n/2\). The arm \(\pi\) ends near \(\partial\La_{Mn}\) and the inner arm ends at \(\La_n\).

\emph{Points \(x\) in the bulk.} If \(x\) has distance at least \(n/10\) from \(\La_n\) and from \(\partial\La_{Mn}\), all six arms reach distance \(n/20\). By Lemma~\ref{le:arms} and \eqref{eq:defects} the expected number of such \(x\) is at most \(Cn^2(\log n)^{k'}n^{-2-c}\to0\). Here and below \(k'\) depends only on \(k\).

\emph{Points \(x\) near \(\La_n\).} Let \(x\) have distance about \(\rho\) from \(\La_n\) and about \(\tau\ge\rho\) from the nearest corner of \(\La_n\), with \(\rho\) and \(\tau\) dyadic. (Values below a constant are replaced by this constant.) There are six arms up to distance \(\rho/2\). Between distances \(2\rho\) and \(\tau/2\) of a closest point of \(\La_n\) there are three arms in a half-plane: \(\gamma_1,\pi,\gamma_1\) in case (1a) and \(\hat\zeta,\pi+s,\hat\zeta\) in case (2a). Between distances \(2\tau\) and \(n/2\) of the corner there is still one arm along \(\gamma_1\). There are at most \(C\rho\tau\) such points. By \eqref{eq:sum} with \(N=n\) their expected number is at most \(C(\log n)^{k'}n^{-a}\to0\).

\emph{Points \(x\) near \(\partial\La_{Mn}\).} The count is the same. The three arms in the half-plane are \(\zeta\), the inner arm and \(\zeta\) in case (1a), and \(\hat\zeta,\gamma_1,\hat\zeta\) in case (2a).

\emph{Points \(y\).} At most \(C\tau\) possible points \(y\) have distance about \(\tau\) from the nearest corner of \(\La_{Mn}\). There are three arms in a half-plane up to distance \(\tau/2\) and one arm between distances \(2\tau\) and \(n/2\). By \eqref{eq:sumb} the expected number is at most \(C(\log n)^{k'}n^{-a}\to0\).
\end{proof}

\subsection{Alternating circuits}

If \(t_{\mathrm o}(\gamma_1)\ge1\), let \(\gamma_2\) be the innermost \(\omega_1\)-open circuit around \(\gamma_1\) with edges in \(\Out(\gamma_1)\). As before, \(t_{\mathrm o}(\gamma_1)=1+t'\), where \(t'\) is the largest number of disjoint \(\omega_1\)-open circuits around \(\gamma_2\), inside \(\La_{Mn}\) and disjoint from \(\gamma_2\). Now we exchange the colours outside \(\gamma_2\) in the same way. Lemma~\ref{le:switch} holds again with the roles of the colours exchanged. The only change is the inner arm. Every edge of \(\gamma_2\) is joined on its inner side to \(\gamma_1\) by a closed path. We continue this path along \(\gamma_1\), which has diameter at least \(2n\). So the inner arm has one colour and reaches distance \(n/2\). At step \(j\ge2\) the inner arm goes from \(\gamma_j\) to \(\gamma_{j-1}\) and then along \(\gamma_{j-1}\).

Let \(N_n^M\) be the length of the following sequence of circuits inside \(\La_{Mn}\) in one configuration: \(\gamma_1\), the innermost closed circuit around \(\La_n\); \(\gamma_2\), the innermost open circuit around \(\gamma_1\); \(\gamma_3\), the innermost closed circuit around \(\gamma_2\); and so on. By \eqref{eq:circuits}, BK and RSW the numbers \(T_n^M\), \(n\ge1\), are tight; see Section~\ref{sec:moments}. On the event \(T_n^M\le k\) we make at most \(k+1\) exchanges, and with probability tending to \(1\) none of them changes the count. After them we have a configuration of critical percolation with \(N_n^M=T_n^M\). (If there is no further circuit, we leave the configuration as it is.) Hence on \(\Z^2\)
\begin{equation}\label{eq:tv}
 \text{the total variation distance between the laws of \(T_n^M\) and \(N_n^M\) tends to }0 .
\end{equation}
On \(\Tr\) the two laws are equal. There \eqref{eq:circuits} holds with circuits of sites, by the same proof. Outside the innermost closed circuit the sites are independent and open with probability \(\frac12\), so their colours can be exchanged without any shift. This is the argument of \cite[Proposition~2.4]{Yao}, there for discs and from the outside.

\subsection{Counting loops}

The interface loops separate open from closed clusters. On \(\Z^2\) they run between open clusters and clusters of the closed dual edges, through the midpoints of the edges. On \(\Tr\) they run between open and closed sites. A loop \emph{surrounds} a set if it has nonzero winding number around each of its points. Let \(m_n^M\) be the number of interface loops that surround \(\La_{n+2}\) and lie inside \(\La_{Mn-2}\), and \(\overline m_n^M\) the number of those that surround \(\La_{n-2}\) and lie inside \(\La_{Mn+2}\).

\begin{lemma}\label{le:loops}
For \(n\ge3\), on both lattices, \(m_n^M\le N_n^M\le\overline m_n^M+1\).
\end{lemma}

\begin{proof}
If two nested circuits have opposite colours, the outer boundary of the cluster of the inner one is a loop between them, and it surrounds the inner circuit. Different pairs of consecutive circuits \(\gamma_j,\gamma_{j+1}\) give different loops. This proves the upper bound.

For the lower bound let \(L_1,\dots,L_m\) be the loops counted by \(m=m_n^M\), from the inside to the outside. Just outside each \(L_i\) there is a circuit of one colour. For \(i\ge2\) the loop \(L_i\) is the outer boundary of a cluster \(\cK\) of the other colour, and \(\cK\) lies outside \(L_{i-1}\). So \(L_{i-1}\) lies in a bounded face of \(\cK\), and \(\cK\) contains a circuit around \(L_{i-1}\). The colour just outside \(L_{i-1}\) is the colour of \(\cK\), since otherwise there would be a loop between \(L_{i-1}\) and \(L_i\). So the circuits just outside \(L_1,\dots,L_m\) have alternating colours. The sequence in the definition of \(N_n^M\) is the longest sequence of alternating nested circuits that starts with a closed one. If the circuit just outside \(L_1\) is closed, it follows that \(N_n^M\ge m\).

If it is open, \(L_1\) is the outer boundary of a closed cluster \(\cK_1\), and it is enough to find a closed circuit around \(\La_n\) in \(\cK_1\), since then \(N_n^M\ge m+1\). On \(\Tr\) the sites of \(\cK_1\) next to \(L_1\) have a neighbour outside \(\La_{n+2}\), so they are not in \(\La_n\). They wind once around \(\La_n\) and contain a circuit. On \(\Z^2\) every vertex of \(\La_n\) lies in a bounded face of the dual graph \(\cK_1\). Two neighbouring vertices lie in the same face or in two faces with a common edge. So all of \(\La_n\) lies inside the outer cycle of one block of \(\cK_1\).
\end{proof}

\paragraph{The limit.} Scale the lattices by \(\delta=1/n\). On \(\Z^2\) the interface loops converge in law to the nested whole-plane CLE\(_6\), which we call \(\Gamma\), by \cite[Theorem~1.1(ii)]{OAI} with \(q=1\). Here all loops of diameter above any fixed \(\varepsilon\) are matched one to one with loops of the other collection, up to a small distance.

On \(\Tr\) Camia and Newman \cite{CN} proved convergence to the same object. (That their limit is CLE\(_6\) is well known; it is recalled after \cite[Theorem~2.1]{Yao} and, for the whole plane, in \cite[p.~104]{OAI}.) They use the Hausdorff distance between collections of loops. This implies the matching. Suppose that two different discrete loops of diameter at least \(\varepsilon\) in a bounded region are at distance at most \(\eta\). Then every point of the first has four alternating arms between distances \(2\eta\) and \(\varepsilon/4\). The first loop meets at least \(c\varepsilon/\eta\) cells of a grid of mesh \(\eta\), while the expected number of cells with four such arms is at most \(C\eta^{-2}(\eta/\varepsilon)^{5/4-o(1)}\), since the four-arm exponent on \(\Tr\) is \(\frac54\) \cite{SmW}. By Markov's inequality the probability of two such loops is \(O_\varepsilon(\eta^{1/4-o(1)})\). A direct proof of the matching is given in \cite[p.~104]{OAI}.

Let \(m^M\) be the number of loops of \(\Gamma\) that surround \([-1,1]^2\) and lie in \((-M,M)^2\). We claim that on both lattices
\begin{equation}\label{eq:mlimit}
 m_n^M\to m^M\quad\text{and}\quad\overline m_n^M\to m^M\quad\text{in law}.
\end{equation}
For a loop \(\ell\) of \(\Gamma\) that surrounds \(0\) let \(i(\ell)\) and \(j(\ell)\) be the minimum and the maximum of \(\|z\|_\infty\) over \(z\in\ell\). These numbers form a countable set. So for almost every \(t>0\), almost surely no loop has \(i(\ell)=t\) or \(j(\ell)=tM\). Since the law of \(\Gamma\) is scale invariant, this holds for \(t=1\). Almost surely finitely many loops of \(\Gamma\) surround \([-\frac12,\frac12]^2\) and lie in \((-2M,2M)^2\). They are matched with discrete loops, and \(i\), \(j\) and the property of surrounding \(0\) are continuous along the matching, because these loops have positive distance from \(0\). As no loop has \(i(\ell)=1\) or \(j(\ell)=M\), the shifts by \(2/n\) play no role in the limit.

\subsection{Moments}\label{sec:moments}

\(T_n^M\) is at most \(1\) plus the least number of closed edges on a left-right crossing of the rectangle \([n,Mn]\times[-n,n]\), and this is the largest number of disjoint closed top-bottom crossings. By BK and RSW, \(\Prob(T_n^M\ge k+1)\le\varrho_M^k\) for all \(k\) and \(n\), with some \(\varrho_M<1\). This is the last statement of Proposition~\ref{pr:annulus}. Next to every second loop counted by \(\overline m_n^M\) there is a closed circuit, and these circuits are disjoint. So \(\overline m_n^M\) has a tail of the same kind, and by Lemma~\ref{le:loops} so has \(N_n^M\). Hence all moments converge in \eqref{eq:mlimit}. Put
\[
 a(M)=\E m^M,\qquad w(M)=(\Var m^M)^{1/2}.
\]
These numbers depend only on \(\Gamma\). By Lemma~\ref{le:loops}, \(0\le N_n^M-m_n^M\le1+(\overline m_n^M-m_n^M)\). The integer \(\overline m_n^M-m_n^M\) is nonnegative and its mean tends to \(0\), so by the uniform tails it tends to \(0\) in \(L^2\). Hence \(|\E N_n^M-\E m_n^M|\le1+o(1)\), and the standard deviations of \(N_n^M\) and \(m_n^M\) differ by at most that of \(N_n^M-m_n^M\), which is at most \(1+o(1)\). This gives \eqref{eq:annulus} for \(N_n^M\). By \eqref{eq:tv} and the uniform tails it holds for \(T_n^M\). \qed

\section{Summing over scales}\label{sec:scales}

\subsection{Gluing}

We set up the sum for general times, as we need it again in Section~\ref{sec:proof}. Fix an integer \(M\ge5\), put \(n_k=M^k\), and fix \(k_0\ge1\). On \(\Z^2\) let
\[
 X_*=T(0,\partial\La_{n_{k_0}}),\qquad X_k=T(\La_{n_k},\partial\La_{n_{k+1}})\quad(k\ge k_0).
\]
\emph{Block} \(k\) is the set of edges with both ends in \(\La_{n_{k+1}}\) but not both in \(\La_{n_k}\). The blocks are disjoint, and \(X_k\) depends only on block \(k\), since we may take the part of a path after its last visit to \(\La_{n_k}\). So the \(X_k\) are independent, and independent of \(X_*\).

Let \(G_k\) be the sum of three times: the least time of a circuit around \(0\) in \(\La_{n_k}\setminus\La_{n_k/2}\); the same in \(\La_{2n_k}\setminus\La_{n_k}\); and the least time of a crossing of the rectangle \([n_k/2,2n_k]\times[-n_k/2,n_k/2]\) in the long direction. Here \(n_k/2\) stands for its integer part. The shapes in \(G_k\) do not depend on \(M\). Since \(M\ge5\), the \(G_k\) depend on disjoint sets of edges for different \(k\), so they are independent.

\begin{lemma}\label{le:glue}
Let \(K>k_0\) and \(S=X_*+\sum_{k_0\le i<K}X_i\). Then
\begin{equation}\label{eq:glueS}
 S\le T(0,\partial\La_{n_K})\le S+\sum_{k_0\le i<K}G_i .
\end{equation}
For \(k_0\le k<K\) let \(P=T(0,\partial\La_{n_k})\) and \(Q=T(\La_{n_{k+1}},\partial\La_{n_K})\), with \(Q=0\) if \(k=K-1\). Then
\begin{equation}\label{eq:glueP}
 P+X_k+Q\le T(0,\partial\La_{n_K})\le P+X_k+Q+G_k+G_{k+1} .
\end{equation}
The upper bounds remain true if some of the optimal paths and circuits on the right side are replaced by other ones of the same kind, with their own times.
\end{lemma}

\begin{proof}
For a path from \(0\) to \(\partial\La_{n_K}\) consider its first visits to the sets \(\partial\La_{n_i}\). The pieces between them are disjoint. The piece from \(\partial\La_{n_i}\) to \(\partial\La_{n_{i+1}}\) costs at least \(X_i\), the piece up to \(\partial\La_{n_k}\) at least \(P\), and the piece after the first visit to \(\partial\La_{n_{k+1}}\) at least \(Q\). This gives the lower bounds.

For the upper bounds consider the scale \(n_i\). A path from inside that ends on \(\partial\La_{n_i}\) meets the circuit in \(\La_{n_i}\setminus\La_{n_i/2}\), because it starts in \(\La_{n_i/2}\), as \(n_{i-1}\le n_i/5\). A path from \(\La_{n_i}\) to \(\partial\La_{n_{i+1}}\) meets the circuit in \(\La_{2n_i}\setminus\La_{n_i}\), and the long crossing of the rectangle meets both circuits. Paths of the lattice that cross share a vertex. So the optimal paths, the circuits and the crossing form a connected set, and following them we find a path from \(0\) to \(\partial\La_{n_K}\) with at most the claimed time.
\end{proof}

On \(\Tr\) let block \(k\) be the set of sites \(\La_{n_{k+1}}\setminus\La_{n_k}\). With this change the definitions and the lemma hold on \(\Tr\), with the same proof.

\subsection{Proof of Theorem~\ref{th:bernoulli}}

Let the times be \(0\) and \(1\), and let \(k_0=1\). By BK and RSW, \(\Prob(G_k\ge x)\le Ce^{-cx}\) with constants that do not depend on \(k\) or \(M\). In this proof \(C\) never depends on \(M\). On \(\Z^2\) a path that has reached \(\partial\La_{n_{k+1}}\) needs one more edge to leave \(\La_{n_{k+1}}\), so \(0\le T_{n_k}^M-X_k\le1\). On \(\Tr\), \(X_k=T_{n_k}^M\). So by \eqref{eq:annulus} on both lattices
\begin{equation}\label{eq:Xk}
 \limsup_{k\to\infty}|\E X_k-a(M)|\le2,\qquad\limsup_{k\to\infty}|(\Var X_k)^{1/2}-w(M)|\le2 .
\end{equation}
For \(n_K\le n\le n_{K+1}\), monotonicity and \eqref{eq:glueP}, with \(K+1\) and \(K\) in place of \(K\) and \(k\), give \(0\le T(0,\partial\La_n)-T(0,\partial\La_{n_K})\le X_K+G_K+G_{K+1}\). For fixed \(M\) this has a bounded second moment.

\emph{Mean.} By \eqref{eq:glueS}, \(0\le\E T(0,\partial\La_{n_K})-\E S\le CK\). With \eqref{eq:Xk},
\begin{equation}\label{eq:mean}
 \limsup_{n\to\infty}\Bigl|\frac{\E T(0,\partial\La_n)}{\log n}-\frac{a(M)}{\log M}\Bigr|\le\frac C{\log M}
\end{equation}
on both lattices, for all integers \(M\ge5\).

\emph{Variance.} Let \(E=T(0,\partial\La_{n_K})-S\). Resample all edges of block \(k\), and mark the new quantities by a prime. By \eqref{eq:glueP},
\[
 T(0,\partial\La_{n_K})=P+X_k+Q+\vartheta,\qquad 0\le\vartheta\le G_k+G_{k+1},
\]
and the same holds with primes for \(X_k'\) and \(\vartheta'\), while \(P\) and \(Q\) do not change. So \(E-E'=\vartheta-\vartheta'\), and \(\E(E-E')^2\le C\). If we resample the edges inside \(\La_{n_{k_0}}\) instead, the same holds with \(0\le\vartheta\le G_{k_0}\), since \(T(0,\partial\La_{n_K})\) is between \(X_*+T(\La_{n_{k_0}},\partial\La_{n_K})\) and this sum plus \(G_{k_0}\). By the Efron--Stein inequality \cite{ES}, \(\Var E\le CK\). Next \(\Var S=\Var X_*+\sum_{k_0\le k<K}\Var X_k\), and by \eqref{eq:Xk}, \(\limsup_K|(\Var S/K)^{1/2}-w(M)|\le2\). By the triangle inequality for standard deviations
\begin{equation}\label{eq:var}
 \limsup_{n\to\infty}\Bigl|\Bigl(\frac{\Var T(0,\partial\La_n)}{\log n}\Bigr)^{1/2}-\frac{w(M)}{(\log M)^{1/2}}\Bigr|\le\frac C{(\log M)^{1/2}}
\end{equation}
on both lattices.

\emph{The constants.} On \(\Tr\) let \(c_n\) be the time from \(0\) to the circle of radius \(n\) around \(0\). By \cite[Propositions~3.6 and~3.11]{Yao}, \(\E c_n/\log n\to\mu\) and \(\Var c_n/\log n\to\sigma^2\). The square \([-n,n]^2\) lies between the discs of radius \(n\) and \(2n\), so \(T(0,\partial\La_n)\) lies between \(c_n\) and \(c_{2n}\), up to a bounded error. By gluing as in Lemma~\ref{le:glue}, \(c_{2n}-c_n\) has a bounded second moment. So on \(\Tr\) also \(\E T(0,\partial\La_n)/\log n\to\mu\) and \(\Var T(0,\partial\La_n)/\log n\to\sigma^2\). Now \eqref{eq:mean} and \eqref{eq:var} on \(\Tr\) give
\begin{equation}\label{eq:aw}
 \Bigl|\frac{a(M)}{\log M}-\mu\Bigr|\le\frac C{\log M},\qquad\Bigl|\frac{w(M)}{(\log M)^{1/2}}-\sigma\Bigr|\le\frac C{(\log M)^{1/2}} .
\end{equation}
We insert this in \eqref{eq:mean} and \eqref{eq:var} on \(\Z^2\) and let \(M\to\infty\). This proves the limits of the mean and of the variance.

\emph{Almost sure limit on \(\Z^2\).} Fix \(M\). The \(X_k\) are independent with bounded second moments, so by Kolmogorov's strong law \((S-\E S)/K\to0\) almost surely. The \(G_k\) are independent, and their second moments are bounded by a constant that does not depend on \(M\), so \(\limsup_K\frac1K\sum_{i<K}G_i\le C\) almost surely. By \eqref{eq:glueS}, \eqref{eq:Xk} and monotonicity in \(n\),
\[
 \limsup_{n\to\infty}\Bigl|\frac{T(0,\partial\La_n)}{\log n}-\frac{a(M)}{\log M}\Bigr|\le\frac C{\log M}\quad\text{almost surely, for all integers }M\ge5 .
\]
With \eqref{eq:aw} and \(M\to\infty\) we get \(T(0,\partial\La_n)/\log n\to\mu\) almost surely. As \(T\ge0\) and the means converge to \(\mu\), the convergence is also in \(L^1\). \qed

\section{General laws: one scale}\label{sec:onescale}

From now on \(F\) is as in Theorem~\ref{th:general}, and all paths are on \(\Z^2\). An edge is open if \(t_e=0\), so open edges have probability \(\frac12\). By the definition of \(I\), almost surely every closed edge has \(t_e\ge I\). For \(\varepsilon>0\) a closed edge is called \emph{\(\varepsilon\)-low} if \(t_e\le I+\varepsilon\). Then
\[
 q_\varepsilon=\Prob(t_e\le I+\varepsilon\mid e\text{ closed})=2\bigl(F(I+\varepsilon)-\tfrac12\bigr)>0,
\]
and given the open and closed edges, the closed edges are \(\varepsilon\)-low independently with probability \(q_\varepsilon\).

A superscript \(\B\) denotes the time for the weights \(\1\{t_e>0\}\), that is, the number of closed edges. Then \(T\ge I\,T^{\B}\) almost surely. A superscript \(\rr\) denotes the \emph{restricted} time, for the weights \(t_e\) if \(t_e\le I+1\) and \(\infty\) otherwise. So \(T\le T^{\rr}\).

\paragraph{Regions.} We consider the annulus \(\La_{Mn}\setminus\La_n\) with source \(A=\La_n\) and target \(Z=\partial\La_{Mn}\), or the rectangle \([0,\alpha n]\times[0,n]\) with its left side \(A\) and its right side \(Z\). The numbers \(M\) and \(\alpha\), the \emph{shape}, are fixed. Let \(T^{\B}\), \(T\) and \(T^{\rr}\) be the times from \(A\) to \(Z\) in the region. Let \(T^{(\varepsilon)}\) be the least number of closed edges on a path from \(A\) to \(Z\) all of whose closed edges are \(\varepsilon\)-low.

\begin{lemma}\label{le:links}
For every shape and every \(\varepsilon>0\), \(\Prob(T^{(\varepsilon)}\ne T^{\B})\to0\) as \(n\to\infty\).
\end{lemma}

\begin{proof}
\(T^{\B}\) is tight by RSW and BK. We consider the event \(T^{\B}=j\) with \(1\le j\le k\). Let \(D_i\) be the set of vertices at \(\B\)-time at most \(i\) from \(A\). For \(1\le i\le j\) let \(\gamma_i\) be the closed curve that separates \(D_{i-1}\) from \(Z\). It is a circuit in the annulus and a top-bottom crossing in the rectangle. As in Section~\ref{sec:annulus}, the \(\gamma_i\) are disjoint. Let \(\pi\) be an optimal path for \(T^{\B}\), and let \(e_1,\dots,e_j\) be its closed edges in order. Then \(\pi\) crosses \(\gamma_i\) exactly at \(e_i\).

Let \(\cK_0=D_0\), and for \(1\le i\le j\) let \(\cK_i\) be the open cluster in the region which \(\pi\) visits after \(e_i\). The vertices of \(\cK_i\) have \(\B\)-time \(i\), so these sets are disjoint. A closed edge between \(\cK_{i-1}\) and \(\cK_i\) is called a \emph{link} of the pair \((\cK_{i-1},\cK_i)\). If \(f_i\) is any link of this pair for \(1\le i\le j\), then there is a path from \(A\) to \(Z\) whose closed edges are exactly \(f_1,\dots,f_j\). Different pairs have different links. So it is enough to show for every \(K\) that, with probability tending to \(1\) on the event \(T^{\B}\le k\), all pairs have at least \(K\) links. Then
\[
 \Prob(T^{(\varepsilon)}\ne T^{\B})\le o(1)+\Prob(T^{\B}>k)+k(1-q_\varepsilon)^K ,
\]
and we let \(n\to\infty\), then \(K\to\infty\), then \(k\to\infty\).

\emph{Step A: the clusters are large.} For \(\eta>0\) let \(H_\eta\) be the event that some \(e_i\) is within distance \(\eta n\) of \(Z\), or that some \(\cK_i\) with \(1\le i\le j-1\) has diameter at most \(\eta n\). We claim that
\begin{equation}\label{eq:stepA}
 \lim_{\eta\to0}\limsup_{n\to\infty}\Prob(H_\eta,\ T^{\B}\le k)=0 .
\end{equation}
We cover the region by boxes of side \(\eta n\) and measure distances in units of \(\eta n\). Let \(N=1/\eta\).

If \(\cK_i\) has diameter at most \(\eta n\), then from a box near it there are six disjoint arms: \(\pi\) backwards from \(e_i\), open with at most \(k\) defects; \(\gamma_i\); \(\gamma_{i+1}\); \(\pi\) forwards from \(e_{i+1}\), open with at most \(k\) defects; \(\gamma_{i+1}\); \(\gamma_i\). The pattern is \(1\,0\,0\,1\,0\,0\). Let the box have distance \(\rho\) from the boundary of the region and \(\tau\ge\rho\) from the nearest corner. There are at most \(C\rho\tau\) such boxes. The six arms reach distance \(\rho/2\). Between distances \(2\rho\) and \(\tau/2\) of a closest boundary point there are three arms in a half-plane. Near \(A\) they are \(\gamma_{i+1}\), \(\pi\) forwards and \(\gamma_{i+1}\). Near \(Z\) they are \(\gamma_i\), \(\pi\) backwards and \(\gamma_i\). Near the top and the bottom of the rectangle they are \(\pi\) backwards, \(\gamma_i\) and \(\pi\) forwards. Beyond \(2\tau\) there is one arm, a part of \(\pi\). By Lemma~\ref{le:arms}, \eqref{eq:three}, \eqref{eq:one}, \eqref{eq:defects} and \eqref{eq:sum} the expected number of these boxes is at most \(C|\log\eta|^{k'}\eta^{a}\), with \(k'\) depending only on \(k\).

If \(e_i\) is within \(\eta n\) of \(Z\), there are three arms in a half-plane from the box at \(e_i\) to distance \(\tau/2\): \(\gamma_i\), \(\pi\) backwards and \(\gamma_i\). Beyond \(2\tau\) there is the arm \(\pi\) backwards. There are at most \(C\tau\) such boxes at distance about \(\tau\) from the nearest corner. By \eqref{eq:sumb} their expected number is at most \(C|\log\eta|^{k'}\eta^a\). This proves \eqref{eq:stepA}.

If \(H_\eta\) does not occur, \(\cK_i\) has diameter at least \(\eta n/2\) for \(1\le i\le j\), since \(\cK_j\) contains the part of \(\pi\) from \(e_j\) to \(Z\). The set \(\cK_0\) contains the part of \(\pi\) from \(A\) to \(e_1\).

\emph{Step B: few links are unlikely.} Fix \(\eta\) and \(K\), and suppose that \(H_\eta\) does not occur and that \((\cK_{i-1},\cK_i)\) has fewer than \(K\) links. Let \(e=e_i\), let \(\rho\) be the distance of \(e\) from the boundary of the region, and let \(r_e=\min(\eta n/10,\rho/3)\). Consider the dyadic annuli around \(e\) between distances \(1\) and \(r_e\). We say that an annulus contains a link if an end of the link is in it. At most \(2(K-1)\) of the annuli contain a link other than \(e\). Let \(U_0\) be the annulus formed by a maximal run of consecutive other ones. The open clusters of the two ends of \(e\) both cross \(U_0\). Let \(O\subset\cK_{i-1}\) and \(O'\subset\cK_i\) be open crossings of \(U_0\), and let \(V\) and \(V'\) be the open clusters of \(O\) and \(O'\) in \(U_0\). The crossings \(O\) and \(O'\) divide \(U_0\) into two sectors. In each sector the edges that separate \(V\) from \(O'\) are closed, and they are crossed by a closed path from the inner to the outer boundary of \(U_0\). The same holds for the edges that separate \(V'\) from \(O\). These two closed paths are disjoint. Indeed a common edge would join \(V\) to \(V'\), and it would be a link with both ends in \(U_0\). So \(U_0\) is crossed by six disjoint arms with pattern \(1\,0\,0\,1\,0\,0\). By Lemma~\ref{le:arms} and \eqref{eq:defects} the probability of this for a given \(e\) is at most \(C(\log n)^{2(K-1)}r_e^{-2-c}\).

The number of edges \(e\) with \(\rho\ge\eta n\) is at most \(Cn^2\), so their expected number is at most \(C_\eta(\log n)^{2(K-1)}n^{-c}\to0\). For \(\rho<\eta n\) we also use the three arms in a half-plane beyond distance \(\rho\), up to \(\min(\tau/2,\eta n)\), and one arm beyond distance \(\tau\) from the nearest corner. By assumption \(e\) is not within \(\eta n\) of \(Z\). Near \(A\) the three arms are \(\gamma_i\), \(\pi\) forwards and \(\gamma_i\). Near the top and the bottom they are \(\pi\) backwards, \(\gamma_i\) and \(\pi\) forwards. By \eqref{eq:sum} with \(N=n\) the expected number of these edges is at most \(C_{\eta}(\log n)^{2K+k'}n^{-a}\to0\).
\end{proof}

\begin{corollary}\label{co:prob}
For every shape and every \(\varepsilon\in(0,1)\), \(\Prob\bigl(I\,T^{\B}\le T\le T^{\rr}\le(I+\varepsilon)T^{\B}\bigr)\to1\). So \(T^{\rr}\) is tight, and \(T-I\,T^{\B}\) and \(T^{\rr}-I\,T^{\B}\) tend to \(0\) in probability.
\end{corollary}

\begin{proof}
If \(T^{(\varepsilon)}=T^{\B}\), there is a path with \(T^{\B}\) closed edges, all of weight at most \(I+\varepsilon\le I+1\).
\end{proof}

\section{General laws: tails}\label{sec:tails}

\begin{lemma}\label{le:restricted}
There are \(C,c,\kappa>0\) and \(N_0\), depending only on \(F\) and the shape, such that for all \(n\ge N_0\) the restricted time \(T^{\rr}\) of the region satisfies
\begin{equation}\label{eq:tail}
 \Prob(T^{\rr}\ge x)\le Ce^{-cx}\quad(0\le x\le\kappa n),\qquad\Prob(T^{\rr}\ge\kappa n)\le Ce^{-cn}.
\end{equation}
The same holds for the least restricted time of a circuit around \(0\) in \(\La_{2n}\setminus\La_n\). The number \(\kappa\) may be replaced by a smaller one, with a smaller \(c\) in the second bound.
\end{lemma}

\begin{proof}
The annulus can be crossed by a crossing of the rectangle \([n,Mn]\times[-n,n]\), and a circuit can be made of crossings of four rectangles. So we consider the rectangle \([0,\alpha n]\times[0,n]\).

\emph{Good blocks.} Divide the plane into square blocks of side \(m\). A block is \emph{good} if each of the three horizontal rows and each of the three vertical columns of three blocks in the \(3\times3\) square of blocks around it has a crossing in its long direction with restricted time at most \(C_0\). For every \(\delta>0\) there are, by Corollary~\ref{co:prob}, \(C_0\) and \(N_1\) such that for \(m\ge N_1\) a block is good with probability at least \(1-\delta\). Blocks at distance at least \(4\) from each other are good independently. Along a path of \(v\) good blocks, each sharing a side with the next one, the crossings centred at these blocks form a connected set with restricted time at most \(2C_0v\).

\emph{A row of blocks.} Let \(1\le i\le n/N_1\) and \(m=\lfloor n/i\rfloor\). Take the row of blocks through the middle of the rectangle, and extend it by \(\lceil i/4\rceil+2\) blocks beyond both ends. It has at most \(Ci\) blocks. Let \(v\) be the total number of blocks in the *-connected clusters of bad blocks that this row meets. (Two blocks are *-neighbours if they share a side or a corner.) The row and these clusters form a *-connected set, so \(\Prob(v\ge u)\le C^{i+u}\delta^{cu}\). We choose \(\delta\) so small that \(\Prob(v\ge i/4)\le e^{-i}\) for all large \(i\).

Suppose that \(v<i/4\). From now on we consider only the clusters that the row meets. The \emph{hull} of such a cluster is the cluster together with the blocks that it surrounds. The hull of a cluster of \(v'\) blocks has at most \(v'\) columns, so it contains at most \(v'\) blocks of the row. Hence each of the two extensions contains a block of the row that lies in no hull. Such a block is good. Start from it in the left extension and walk along the row to the right. If the next block lies in a hull, consider the largest hull that contains it. Walk around it along its outer boundary, to the block of the row that follows the last block of this hull in the row, and continue until the walk is in the extension on the right side. (A hull that contains the last block of the row has fewer than \(i/4\) columns, so the walk is in this extension before it meets such a hull.) The outer boundary is connected by steps between blocks with a common side, and has at most \(8v'\) blocks. They are good, because a bad *-neighbour of the cluster would belong to it. They lie in no other hull, because the hull is a largest one. The walk moves to the right in each round, so it reaches this extension. It uses at most \(Ci\) good blocks and stays within \(i/4+3\) rows of the middle row.

So for large \(i\) there is a path of restricted time at most \(C_2i\) that starts to the left of the rectangle, ends to the right of it and stays between the heights \(0\) and \(n\). Consider its first visit to the right side of the rectangle and its last visit to the left side before that. The piece between them is a crossing in the rectangle. This proves
\[
 \Prob(T^{\rr}>C_2i)\le Ce^{-i}\qquad(1\le i\le n/N_1),
\]
where small \(i\) are covered by the choice of \(C\). Take \(\kappa=C_2/(2N_1)\) and \(c\) small.
\end{proof}

\begin{lemma}\label{le:moments}
Suppose that \(\Prob(t_e>x)\le Cx^{-b}\) for some \(b>0\) and all \(x>0\). Then there is \(N_2\), depending only on \(F\) and the shape, such that for \(n\ge N_2\) the second moments of \(T\) for the region and of the least time of a circuit around \(0\) in \(\La_{2n}\setminus\La_n\) are bounded by a constant that depends only on \(F\) and the shape. Moreover the squares of these times are uniformly integrable in \(n\ge N_2\).
\end{lemma}

\begin{proof}
For \(x\le\kappa n\) we use \(T\le T^{\rr}\) and \eqref{eq:tail}. The region has at least \(n/2\) disjoint straight crossings with at most \(Cn\) edges each, and in the case of circuits there are \(n\) disjoint square circuits with at most \(Cn\) edges. If one of these paths has a time larger than \(x\), then it has an edge with a time larger than \(x/(Cn)\). So
\[
 \Prob(T>x)\le\bigl(Cn\,(n/x)^b\bigr)^{n/2}.
\]
There is \(C'\) such that this is at most \(x^{-4}e^{-n}\) for \(x\ge n^{C'}\) and large \(n\). For \(\kappa n\le x\le n^{C'}\) we have \(\Prob(T\ge x)\le\Prob(T^{\rr}\ge\kappa n)\le Ce^{-cn}\). Hence \(\E T^2\) and the part of \(\E T^2\) from values \(T\ge L\) are at most
\[
 C\int_0^\infty xe^{-cx}\,dx+Cn^{2C'}e^{-cn}+C\quad\text{and}\quad Ce^{-cL/2}+Cn^{2C'}e^{-cn}\1\{n^{C'}\ge L\}+CL^{-2},
\]
up to constants. The second expression tends to \(0\) as \(L\to\infty\), uniformly in \(n\ge N_2\).
\end{proof}

If \(\E\min(t_1,\dots,t_4)^p<\infty\) for \(p=1\) or \(p=2\), then \(\Prob(t_e>x)^4\le Cx^{-p}\), and Lemma~\ref{le:moments} applies.

\section{General laws: proof of Theorem~\ref{th:general}}\label{sec:proof}

Fix an integer \(M\ge5\) and use the notation of Section~\ref{sec:scales} for the times \(t_e\). Let \(X_k^{\B}\) be the quantities for the times \(\1\{t_e>0\}\), and let \(X_k^{\rr}\), \(G_k^{\rr}\) be the restricted ones. The shapes in use are the annulus for \(X_k\) and the three shapes in \(G_k\), which do not depend on \(M\). We choose \(k_0\) such that \(n_{k_0}\) is larger than twice the constants \(N_0\) and \(N_2\) for these shapes. Constants written \(C_F\) depend on \(F\) but not on \(M\). By \eqref{eq:Xk}, applied to the times \(\1\{t_e>0\}\),
\begin{equation}\label{eq:XkB}
 \limsup_{k\to\infty}|\E X_k^{\B}-a(M)|\le2,\qquad\limsup_{k\to\infty}|(\Var X_k^{\B})^{1/2}-w(M)|\le2 .
\end{equation}

\paragraph{Part (b).} There are four disjoint straight paths from \(0\) to \(\partial\La_{n_{k_0}}\). So \(\Prob(X_*>x)\le n_{k_0}^4\,\Prob(t_e>x/n_{k_0})^4\), and this is integrable in \(x\), because \(\E\min(t_1,\dots,t_4)<\infty\). Hence \(X_*\) is integrable. By Corollary~\ref{co:prob} and Lemma~\ref{le:moments}, \(\E X_k-I\,\E X_k^{\B}\to0\) as \(k\to\infty\), and \(\E G_k\le C_F\). By \eqref{eq:glueS} and \eqref{eq:XkB},
\[
 \limsup_{K\to\infty}\Bigl|\frac{\E T(0,\partial\La_{n_K})}{K\log M}-\frac{I\,a(M)}{\log M}\Bigr|\le\frac{C_F}{\log M}.
\]
\(T(0,\partial\La_n)\) is monotone in \(n\), and by \eqref{eq:glueP} \(\E T(0,\partial\La_{n_{K+1}})-\E T(0,\partial\La_{n_K})\le\E(X_K+G_K+G_{K+1})\), which is bounded for fixed \(M\). So we may replace \(n_K\) by \(n\) and \(K\log M\) by \(\log n\). By \eqref{eq:aw}, \(a(M)/\log M\to\mu\), and with \(M\to\infty\) we obtain (b).

\paragraph{Part (a).} The lower bound follows from \(T\ge I\,T^{\B}\) and Theorem~\ref{th:bernoulli}. For the upper bound let \(\kappa\) be the smallest of the numbers in Lemma~\ref{le:restricted} for the shapes in use, and put
\[
 \hat X_k=X_k^{\rr}\,\1\{X_k^{\rr}<\kappa n_k\},\qquad\hat G_k=G_k^{\rr}\,\1\{G_k^{\rr}<\kappa n_k\}.
\]
By Lemma~\ref{le:restricted} the probabilities \(\Prob(X_k^{\rr}\ge\kappa n_k)+\Prob(G_k^{\rr}\ge\kappa n_k)\) are summable over \(k\). So almost surely only finitely many \(k\) have \(X_k^{\rr}\ge\kappa n_k\) or \(G_k^{\rr}\ge\kappa n_k\). For these \(k\) we use the unrestricted optimal paths and circuits, which have finite times, and for the others the restricted ones. By the last statement of Lemma~\ref{le:glue}, almost surely for all \(K\)
\begin{equation}\label{eq:upper}
 T(0,\partial\La_{n_K})\le Y+\sum_{k_0\le k<K}\hat X_k+\sum_{k_0\le k<K}\hat G_k ,
\end{equation}
where \(Y\) is a finite random variable that does not depend on \(K\).

The variable \(\hat X_k\) depends only on block \(k\), and \(\hat G_k\) only on the edges used in the definition of \(G_k\). So the \(\hat X_k\) are independent, and so are the \(\hat G_k\). By \eqref{eq:tail} they have uniform exponential tails, and for \(\hat G_k\) the constants do not depend on \(M\). So their second moments are bounded, those of \(\hat G_k\) by some \(C_F\). By Corollary~\ref{co:prob} and since \(\Prob(X_k^{\rr}\ge\kappa n_k)\to0\), \(\hat X_k-I\,X_k^{\B}\to0\) in probability, and with the exponential tails \(\E\hat X_k-I\,\E X_k^{\B}\to0\). By Kolmogorov's strong law, applied to each of the two sums, and \eqref{eq:XkB}, the right side of \eqref{eq:upper} is almost surely at most \(K\bigl(I\,a(M)+2I+C_F+o(1)\bigr)\). We divide by \(K\log M\) and use the monotonicity in \(n\). This gives
\[
 \limsup_{n\to\infty}\frac{T(0,\partial\La_n)}{\log n}\le\frac{I\,a(M)+2I+C_F}{\log M}\quad\text{almost surely}
\]
for all integers \(M\ge5\). With \eqref{eq:aw} and \(M\to\infty\) this proves (a).

\paragraph{Part (c).} As in (b), \(X_*\) has a finite second moment. Let \(E=T(0,\partial\La_{n_K})-S\). Resample block \(k\) with \(k_0\le k<K\), or the edges inside \(\La_{n_{k_0}}\). As in Section~\ref{sec:scales}, \(E-E'=\vartheta-\vartheta'\) with \(0\le\vartheta\le G_k+G_{k+1}\), or \(0\le\vartheta\le G_{k_0}\), and the same for \(\vartheta'\). By Lemma~\ref{le:moments} and the Efron--Stein inequality, \(\Var E\le C_FK\).

Next, \(\Var S=\Var X_*+\sum_{k_0\le k<K}\Var X_k\). By Corollary~\ref{co:prob} and Lemma~\ref{le:moments}, \(X_k-I\,X_k^{\B}\to0\) in \(L^2\). So \(\limsup_K|(\Var S/K)^{1/2}-I\,w(M)|\le2I\), and by the triangle inequality for standard deviations
\[
 \limsup_{K\to\infty}\Bigl|\Bigl(\frac{\Var T(0,\partial\La_{n_K})}{K\log M}\Bigr)^{1/2}-\frac{I\,w(M)}{(\log M)^{1/2}}\Bigr|\le\frac{C_F}{(\log M)^{1/2}} .
\]
For \(n_K\le n\le n_{K+1}\) the difference \(T(0,\partial\La_n)-T(0,\partial\La_{n_K})\) is between \(0\) and \(X_K+G_K+G_{K+1}\), which has a bounded second moment for fixed \(M\). So the bound holds with \(n\) and \(\log n\) in place of \(n_K\) and \(K\log M\). By \eqref{eq:aw}, \(w(M)/(\log M)^{1/2}\to\sigma\), and with \(M\to\infty\) we obtain (c). \qed

\section{Remarks}

\paragraph{A simulation.} As a consistency check, for instance against a lost factor between the two lattices, the times \(T(0,\partial\La_n)\) for \(n=8,16,\dots,256\) were simulated on \(\Z^2\) with times \(0\) and \(1\), in 40000 samples. Between \(n=16\) and \(n=256\) the mean grows with slope \(0.0909\pm0.0008\) in \(\log n\) and the variance with slope \(0.071\pm0.002\). The limits in Theorem~\ref{th:bernoulli} are \(0.0919\) and \(0.0719\). The proof does not use these numbers, and boxes of this size could not single out the constants.

\paragraph{Scope.} By \eqref{eq:aw} the constants are those of the number of nested loops of CLE\(_6\) per unit of \(\log\) scale. The comparison uses that the edges are independent and that the dual of \(\Z^2\) is a translate of \(\Z^2\). We make no claim for other planar lattices or for dependent percolation models, and nothing here is new for the triangular lattice. The theorems are about times from a point to the boundary of a box. We do not treat times between two points. We obtain no rate of convergence, because the convergence of the loops comes without one.

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, run the simulation, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.


\begin{thebibliography}{99}
\raggedright\small
\setlength{\itemsep}{0.5pt}
\bibitem{BK}
J.~van den Berg and H.~Kesten.
Inequalities with applications to percolation and reliability.
\emph{J. Appl. Probab.} \textbf{22} (1985), 556--569. \doi{10.2307/3213860}.

\bibitem{CN}
F.~Camia and C.~M.~Newman.
Two-dimensional critical percolation: the full scaling limit.
\emph{Comm. Math. Phys.} \textbf{268} (2006), 1--38. \doi{10.1007/s00220-006-0086-1}.

\bibitem{CCD}
J.~T.~Chayes, L.~Chayes and R.~Durrett.
Critical behavior of the two-dimensional first passage time.
\emph{J. Stat. Phys.} \textbf{45} (1986), 933--951. \doi{10.1007/BF01020583}.

\bibitem{DHL}
M.~Damron, J.~Hanson and W.-K.~Lam.
Universality of the time constant for 2D critical first-passage percolation.
\emph{Ann. Appl. Probab.} \textbf{33} (2023), 1701--1731. \doi{10.1214/22-AAP1808}. Cited from \arxiv{1904.12009}v1.

\bibitem{DLW}
M.~Damron, W.-K.~Lam and X.~Wang.
Asymptotics for 2D critical first passage percolation.
\emph{Ann. Probab.} \textbf{45} (2017), 2941--2970. \doi{10.1214/16-AOP1129}.

\bibitem{DMT}
H.~Duminil-Copin, I.~Manolescu and V.~Tassion.
Planar random-cluster model: fractal properties of the critical phase.
\emph{Probab. Theory Related Fields} \textbf{181} (2021), 401--449. \doi{10.1007/s00440-021-01060-6}. Cited from \arxiv{2007.14707}v2.

\bibitem{ES}
B.~Efron and C.~Stein.
The jackknife estimate of variance.
\emph{Ann. Statist.} \textbf{9} (1981), 586--596. \doi{10.1214/aos/1176345462}.

\bibitem{Jardine}
J.~Jardine.
Independent audit of OpenAI's math release (openai/math): final report, version~3.
Zenodo, October 28, 2026. \doi{10.5281/zenodo.23748731}.

\bibitem{JY}
J.~Jiang and C.-L.~Yao.
Critical first-passage percolation starting on the boundary.
\emph{Stochastic Process. Appl.} \textbf{129} (2019), 2049--2065. \doi{10.1016/j.spa.2018.06.008}. Cited from \arxiv{1612.01803}v3.

\bibitem{Kesten80}
H.~Kesten.
The critical probability of bond percolation on the square lattice equals \(\frac12\).
\emph{Comm. Math. Phys.} \textbf{74} (1980), 41--59. \doi{10.1007/BF01197577}.

\bibitem{KZ}
H.~Kesten and Y.~Zhang.
A central limit theorem for ``critical'' first-passage percolation in two dimensions.
\emph{Probab. Theory Related Fields} \textbf{107} (1997), 137--160. \doi{10.1007/s004400050080}.

\bibitem{OAI}
OpenAI.
Square-lattice FK interfaces and nested loops for \(1\le q<4\).
Preprint, OpenAI Math Release, September 23, 2026. \href{https://github.com/openai/math/blob/4eaee87548250b2682affda7d05d947c05554bae/preprints/Square-lattice-FK-interfaces-and-nested-loops-for-1-leq-q-lt-4-September-23-2026/paper.pdf}{PDF at commit \texttt{4eaee87}}.

\bibitem{Reimer}
D.~Reimer.
Proof of the van den Berg--Kesten conjecture.
\emph{Combin. Probab. Comput.} \textbf{9} (2000), 27--32. \doi{10.1017/S0963548399004113}.

\bibitem{Russo}
L.~Russo.
A note on percolation.
\emph{Z. Wahrsch. Verw. Gebiete} \textbf{43} (1978), 39--48. \doi{10.1007/BF00535274}.

\bibitem{SSW}
O.~Schramm, S.~Sheffield and D.~B.~Wilson.
Conformal radii for conformal loop ensembles.
\emph{Comm. Math. Phys.} \textbf{288} (2009), 43--53. \doi{10.1007/s00220-009-0731-6}.

\bibitem{SW78}
P.~D.~Seymour and D.~J.~A.~Welsh.
Percolation probabilities on the square lattice.
\emph{Ann. Discrete Math.} \textbf{3} (1978), 227--245. \doi{10.1016/S0167-5060(08)70509-0}.

\bibitem{SmW}
S.~Smirnov and W.~Werner.
Critical exponents for two-dimensional percolation.
\emph{Math. Res. Lett.} \textbf{8} (2001), 729--744. \doi{10.4310/MRL.2001.v8.n6.a4}.

\bibitem{TYZ}
J.~Tsai, S.~C.~P.~Yam and W.~Zhou.
Conformal invariance of the exploration path in 2-d critical bond percolation in the square lattice.
Preprint, 2013. \arxiv{1112.2017}v5.

\bibitem{Yao14}
C.-L.~Yao.
Law of large numbers for critical first-passage percolation on the triangular lattice.
\emph{Electron. Commun. Probab.} \textbf{19} (2014), no.~18, 1--14. \doi{10.1214/ECP.v19-3268}.

\bibitem{Yao}
C.-L.~Yao.
Limit theorems for critical first-passage percolation on the triangular lattice.
\emph{Stochastic Process. Appl.} \textbf{128} (2018), 445--460. \doi{10.1016/j.spa.2017.05.002}. Cited from \arxiv{1602.00065}v2.

\bibitem{Zhang}
Y.~Zhang.
Double behavior of critical first-passage percolation.
In \emph{Perplexing Problems in Probability}, Progr. Probab. \textbf{44}, Birkh\"auser, 1999, 143--158. \doi{10.1007/978-1-4612-2168-5_8}.

\bibitem{ZhouSLE}
W.~Zhou.
SLE\(_6\) and 2-d critical bond percolation on the square lattice.
Preprint, 2026. \arxiv{2409.03235}v7.
\end{thebibliography}
\end{document}